\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\ResearchSetup{Single-deletion tags under periodic checksums}{Adrián Castro}{Single-deletion tags under periodic checksums}{Coding theory}{Preprint}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathcal C}
\newcommand{\ma}{\operatorname{maj}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\res}[2]{\left\langle #1\right\rangle_{#2}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\word}[1]{\texttt{#1}}
\begin{document}
\ResearchOpening
\begin{abstract}
How many values must a reliable external tag take to recover
an identifier after one digit is deleted or inserted?
For all decimal strings satisfying the GTIN-13 check equation,
we construct a tag with twenty values without altering the identifier. The largest family of pairwise confusable
originals has size thirteen. The unrestricted minimum remains
between thirteen and twenty.

We determine the minimum for tags that add arbitrary functions of
individual adjacent differences modulo five and of the last residue
modulo five. The entire parity pattern may select the functions,
and the output group may be any finite abelian group. A
computer-assisted proof gives a minimum of twenty and exactly
sixteen optimal partitions on the even digits. Each extends to
decimal words.

For periodic unit weights we also determine the leading term of
the minimum number of attained values in the corresponding table
model. When the alphabet splits into two coprime factors and the
weights agree modulo the second, the coefficient is the least
average positive residue of a nonzero multiple of the weights
modulo the first. For the alternating decimal check it is $3/2$.
\end{abstract}

\section{The recovery problem}

Suppose a single deletion leaves \word{123123123123}.
The missing digit could have occupied any of thirteen places. In each gap exactly one digit restores the GTIN-13
check, and the thirteen results are distinct. A reliable side
channel must distinguish them. Simply numbering the gaps does
not supply a tag. The sender sees the original before the error
and has to choose one value that works for \emph{every} deletion
of that word.

Write $\Z_q=\Z/q\Z$, denote least nonnegative residues by
$\res{u}{q}$, and let $\F_5=\Z_5$. Write $\ind{E}$ for the indicator of $E$.
For unit weights $w_1,\ldots,w_n$ modulo $q$ and target $t$, let
\[
  \C_t=\left\{x\in\Z_q^n:\ \sum_{i=1}^{n} w_i x_i=t\pmod q\right\}.
\]
All $q^{n-1}$ solutions are eligible. Any digit can be lost, including the check digit.
A \emph{trace} is a word obtained by deleting one coordinate.
In $G_t$, two distinct members of $\C_t$ are adjacent if they
have a common trace. A correct tag is exactly a proper colouring
of $G_t$. Each possible original for the same trace needs a
different colour, and testing colours suffices to decide which
one was sent. The smallest possible number of values is therefore
$\chi(G_t)$, an instance of the one-shot side-information problem
of Witsenhausen~\cite{wit}.

Two equal-length words sharing a trace have a common one-symbol
supersequence. Insert both removed symbols in the trace in the
required order. Conversely, delete both distinguished positions
of such a supersequence to get a common trace. Hence a single
\emph{insertion} gives exactly the same graph. The known original
length distinguishes the two kinds of error.

\paragraph{Scope.}
For GTIN-13 we use $q=10$, $n=13$, $t=0$ and alternating
weights $1,3,\ldots,1$ from the left~\cite{gs1}. The last
digit is included. Leading zeroes are allowed. We model
the digit string after transcription, as from an EAN-13
barcode, without allocation rules, catalogue information
or an optical channel. The tag is chosen before the edit and sent separately.
Both the tag and its association with the record must be reliable.

\subsection{Related work and contribution}

Levenshtein's binary result~\cite{lev} and Tenengolts' nonbinary
construction~\cite{ten} underlie the conventional syndrome in
Section~\ref{sec:ordinary}. Cullina and coauthors
\cite{colour,composition} studied deletion-graph colourings and
composition constraints. A large single code gives one independent
set. Our task requires a partition of the entire prescribed language.
The length change detects the edit type under our promise. For general
check-digit systems see~\cite{chen}.

Sending a VT syndrome for synchronisation has precedent in
Venkataramanan, Narasimha Swamy and Ramchandran~\cite[Sec.~III]{sync}.
Moment balancing~\cite{templates} and systematic
encoding~\cite{systematic} use positions that the encoder can set.
Here every position is fixed. Li, Gabrys and Farnoud~\cite[Theorem~3]{colouring}
construct systematic redundancy from confusion-graph colourings.
The sketch of Ye, Sun and Ge~\cite[Corollary~IV.1]{burst} also
gives a tag here by taking burst size one and restricting its
domain. Its fibres even correct substitutions. The question here is
the number of values used under a specified check. A bound on
redundancy up to an additive constant in bits can hide the entire
difference between two such counts.

Horbatyi and Usatyi~\cite{dual} screen positional-moment classes
of an existing linear code for deletion conflicts. The distinction
is visible already in the even part of our language, identified
with a linear code over $\F_5$. The words \word{8080000000004}
and \word{0820000000004} give the common trace \word{080000000004}.
Both have integer moment $\sum_i i\res{x_i}{5}=64$, hence lie in
class 11 modulo $13(5-1)+1=53$ in the convention of
\cite[eqs.~(3)--(4)]{dual}. This is a conflicting class of that
moment. Our tag gives 3 and 5, respectively. We require a rule
that covers every valid word.

Our construction builds on differential VT coding by Nguyen,
Cai and Siegel~\cite{dvt} and the comparison identity of Babu
et al.~\cite{babu}. Nonuniform positional weights also occur in
binary deletion decoding~\cite{monotone}.
Section~\ref{sec:construction} identifies an inherited special case
and proves correction for varying costs and tied residues.

The main converse for periodic checks is Theorem~\ref{thm:periodic}.
Corollary~\ref{cor:stability} describes the local equality case for
alternating weights. The finite proof of Theorem~\ref{thm:dtab}
in Appendix~\ref{app:dtab} does not use this limit. On fixing all digits to be even, it reduces the
\emph{generated group with its check projection} to seventeen
types for contenders using at most twenty labels. It classifies
the optimal partitions on this restriction. Theorem~\ref{thm:clique} determines exactly
what a clique argument can prove without a table restriction.

\section{A tag with twenty values}\label{sec:construction}

Here is the complete encoder for GTIN-13. For digit $d$, put
$r(d)=d\bmod 5$ and $b(d)=d\bmod 2$. Order the digits lexicographically
by $(r,b)$, so their order is
\[
       0,\ 5,\ 6,\ 1,\ 2,\ 7,\ 8,\ 3,\ 4,\ 9.
\]
Write $\delta(u,v)=\ind{u>v}$ in this order. Let $h_i=2$ at odd
positions and $h_i=1$ at even positions. Set $P_i=\sum_{j=1}^i h_j$,
with $P_0=0$. The tag is
\begin{equation}\label{eq:tag}
 T(x)=\res{\sum_{i=1}^{12}P_i\delta(x_i,x_{i+1})
         -\frac{1}{5}\sum_{i=1}^{13} h_i r(x_i)}{20}.
\end{equation}
The quotient is an integer because $h_i\equiv 2w_i\pmod 5$.
No symbol of the identifier changes. The next lemma explains the
choice of prefix sums.

\subsection{The path identity}
Take a finite totally ordered alphabet. For each position choose
$h_i>0$ and a nondecreasing function $f_i$ into $[0,h_i]$.
Set $P_i=\sum_{k\le i}h_k$ and $H=P_n$. Define the real score
\begin{equation}\label{eq:general}
 F(x)=\sum_{k=1}^{n-1} P_k\delta(x_k,x_{k+1})-\sum_{k=1}^n f_k(x_k).
\end{equation}
Compare scores modulo $H$. Use the forward distance
$d_k(u,v)=f_k(v)-f_k(u)+h_k\delta(u,v)$, which lies in $[0,h_k]$.
Different letters can lie at the same coordinate.

\begin{lemma}[Path identity]\label{lem:path}
Suppose two words are obtained by inserting symbols at gaps $i<j$
in the same trace. Write them as
\[
 x=L\,z_i z_{i+1}\cdots z_j\,R,\qquad
 x'=L\,z_{i+1}\cdots z_j z_{j+1}\,R ,
\]
where $L$ has length $i-1$ and $R$ has length $n-j$. For some
$\ell,s\in\{0,1\}$, the difference $F(x)-F(x')$ modulo $H$ has
a representative
\begin{equation}\label{eq:path}
   \ell P_{i-1}+\sum_{k=i}^j d_k(z_k,z_{k+1})+s(H-P_j)
     \quad\text{in }[0,H].
\end{equation}
\end{lemma}
\begin{proof}
If $L$ ends in $a$, set
$\ell=\delta(a,z_i)+\delta(z_i,z_{i+1})-\delta(a,z_{i+1})$.
If $R$ starts with $c$, set
$s=\delta(z_j,z_{j+1})+\delta(z_{j+1},c)-\delta(z_j,c)$.
Use zero when the relevant string is empty. Transitivity of the
order and of its weak reverse makes both values zero or one.
In the descent sum, the interior comparisons have coefficients
$P_k-P_{k-1}=h_k$. Collecting the end comparisons leaves
$\ell P_{i-1}-sP_j$ modulo $H$. For an empty right context the
unused term at $j=n$ is a multiple of $H$. The letter terms add
$\sum_{k=i}^j(f_k(z_{k+1})-f_k(z_k))$. Replacing $-sP_j$ by
$s(H-P_j)$ gives the asserted representative and bounds.
\end{proof}

\subsection{Lifting the check weights}
\begin{theorem}\label{thm:lift}
Let $q=ab$ with $a\ge 2$, $b\ge1$ and $\gcd(a,b)=1$. Suppose the unit weights
$w_i$ all agree modulo $b$. Let $h_i$ be any positive integers with
$h_i\equiv c w_i\pmod a$ for a common integer $c$. Order the letters
by $(r(d),d\bmod b)$ where $r(d)=d\bmod a$. Then
\[
  \res{\sum_{i<n}P_i\delta(x_i,x_{i+1})
        -\frac{\sum_i h_i r(x_i)-\res{ct}{a}}{a}}{H}
\]
is a correct tag on $\C_t$ with at most $H=\sum_i h_i$ values.
\end{theorem}
\begin{proof}
Each gap has exactly one valid filling because its weight is a unit.
Thus distinct confusable words may be written as in
Lemma~\ref{lem:path}. The displayed expression is integral by the
check equation. Its differences agree with the differences for
$f_i(d)=h_i r(d)/a$ in~\eqref{eq:general}. If the tags agree, the representative
in~\eqref{eq:path} is either zero or $H$. All its summands must
simultaneously take their respective minima or maxima. In the first
case each step has the same remainder and is weakly increasing.
In the second case each step has the same remainder and is strictly
decreasing. This follows from $0\le f_i(d)<h_i$.

The original checksum modulo $b$ fixes the ordinary symbol sum
modulo $b$, since the common weight is a unit there. The two inserted
letters thus agree modulo $b$ as well as modulo $a$, so they coincide.
A monotone path with equal endpoints is constant. The supposed
distinct words therefore agree, a contradiction.
\end{proof}

Taking $a=5$, $b=2$ and $c=2$ gives~\eqref{eq:tag}. For $b=1$ the
second coordinate is trivial.
\subsection{Relation to the differential VT syndrome}

Set $r_i=r(x_i)$ and $g_i=r_{i+1}-r_i+a\delta(x_i,x_{i+1})$.
For $f_i=h_i r/a$, summation by parts gives
\begin{equation}\label{eq:diff}
   aF(x)=\sum_{i<n}P_i g_i-Hr_n\pmod{aH}.
\end{equation}
A descending tie, with $r_i=r_{i+1}$ and $x_i>x_{i+1}$ in the
chosen order, gives $g_i=a$ instead of zero. Dropping this
distinction would assign zero to both \word{5500000000000} and
\word{5050000000000}. They have common trace \word{500000000000}.
Equation~\eqref{eq:tag} gives them 3 and 7.

For comparison with~\cite[Def.~6, Constr.~3]{dvt}, repeat each
$a-1-r_i$ in order $h_i$ times to form $z$. With $z_{H+1}=0$
and $\tau_i$ indicating a descending tie, we have
\[
  \sum_{j=1}^{H} j\res{z_j-z_{j+1}}{a}
    = H(a-1)+a F(x)-a\sum_{i<n}P_i\tau_i .
\]
By Babu et al.~\cite[eq.~(12), Lemma~9]{babu}, the moment equals
the symbol sum plus $a$ times the sum of strict ascent positions.
These are exactly the $P_i$ with $r_i>r_{i+1}$.

If $b=1$ and each $h_i=1$, complementation preserves traces and
there are no ties between distinct letters. Modulo $an$ the
syndrome is $n(a-1)+aF$ and $a$ times the tag of
Theorem~\ref{thm:lift} is $aF+\res{ct}{a}$. Correction in this
case follows directly from the known result.

For alternating costs, however, \word{2600000000000} and
\word{6000000000004} share the trace \word{600000000000}.
Their expansions contain respectively two and zero copies of 2.
They cannot have a common one-deletion trace. A different shortcut,
multiplying each digit by its positional weight modulo ten, also
fails. The valid words \word{4200000000000} and \word{2600000000000}
share \word{200000000000}. After multiplication the two symbol sums
are zero modulo ten, both weak-ascent syndromes are 11 modulo 13
and both ordinary differential syndromes are 20 modulo 130.
The path identity treats shifts in the original word.

\subsection{Decoding and an example}
Let $y=y_1\cdots y_{n-1}$. If $a_i$ fills gap $i$, moving the gap
past $y_i$ replaces $a_i y_i$ by $y_i a_{i+1}$. Equating contributions
gives
\begin{equation}\label{eq:slide}
 a_1=w_1^{-1}\left(t-\sum_{k<n}w_{k+1}y_k\right),\qquad
 a_{i+1}=y_i+w_i w_{i+1}^{-1}(a_i-y_i)\quad\text{in }\Z_q .
\end{equation}
Only two letter terms and at most three comparisons change.
For an insertion, slide the position to be removed, updating the
check and tag locally. Either decoder takes $O(n)$ arithmetic
operations for fixed alphabet and bounded weights. Count adjacent
repetitions just once. Equality at two gaps forces both fillings
and all intervening letters to coincide.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrrrrrr@{}}
\toprule
Gap in \word{123123123123}&1&2&3&4&5&6&7&8&9&10&11&12&13\\
\midrule
Inserted digit&2&8&0&2&4&6&2&8&0&2&4&6&2\\
Tag from \eqref{eq:tag}&6&7&8&9&10&11&12&13&14&15&16&17&18\\
\bottomrule
\end{tabular}
\end{center}
For \word{1231232123123} the descents at $3,6,7,10$ give
$\res{5+9+11+15-40/5}{20}=12$. The same tag selects this
word from \word{12312392123123} by removing the extra 9.
The thirteen completions prove $\chi(G_0)\ge13$.

\subsection{Comparison with the ordinary syndrome}\label{sec:ordinary}

For a totally ordered alphabet write
$\ma(x)=\sum_{i<n}i\delta(x_i,x_{i+1})$. Replacing descents by weak
ascents changes this to $\binom{n}{2}-\ma(x)$, so either convention
gives the same information. If two confusable words obtained
at different gaps have equal major index modulo $n$, Lemma~\ref{lem:path} with $h_i=1$ and
$f_i=0$ shows that their connecting path is weakly increasing or
strictly decreasing.

The conventional nonbinary Tenengolts method stores the digit sum
modulo ten and this syndrome modulo $n$. An equal digit sum forces
equal inserted digits, so monotonicity forces the same word.
In the alternating decimal check, every weight is odd. Hence the
digit sum is known modulo two and a sum modulo five suffices.
This proves the preliminary $5n$ upper bound.

Both this tag and the ordinary decimal differential VT moment
attain 65 values at length thirteen. For the latter the parity
of the moment is the digit-sum parity, leaving at most 65 even
residues modulo 130. To see attainment, take thirteen copies of
an odd digit $y$ and change copy $j$ to $\res{y+5}{10}$.
The weighted sum changes from $25y$ by $\pm5w_j$, so the result
is valid. Its digit sum is $13y$ modulo five. For fixed $y$ the
only possible descent is at $j$ if $y<5$ or at $j-1$ if $y\ge5$,
with index 13 or 0 denoting no descent. Thus the major indices
run through all residues modulo thirteen. The comparison identity
of~\cite{babu} gives differential moment
$10j-5+13y\bmod130$. Varying $y$ gives all five even residues
modulo ten and varying $j$ fills each class.

These counts describe the two specified maps. For example, take
the valid words \word{0084000000000} and \word{0886000000000}.
For each, the digit sum modulo five, weak-ascent syndrome and
differential moment give $(2,6,32)$, whereas~\eqref{eq:tag}
gives 4 and 9. Thus even the joint ordinary outputs do not
determine this particular tag. Other compressions remain possible.

\section{A sharp asymptotic result for difference tables}\label{sec:periodic}

Here and below the size of a tag means the number of different
values it takes on valid words. In particular its output group can
be much larger than its size.

Let $q=ab$, $a\ge2$ and $\gcd(a,b)=1$. Read $x_i$ as the pair
$(r_i,y_i)$ of residues modulo $a$ and $b$, respectively. Consider
encoders of the form
\begin{equation}\label{eq:arbitrary}
          c_y(r_n)+\sum_{i=1}^{n-1} f_{y,i}(r_{i+1}-r_i),
          \qquad y=(y_1,\ldots,y_n).
\end{equation}
The tables on $\Z_a$ are arbitrary and use the full secondary
string $y$. Addition is in a finite abelian group, including
direct products. We count the \emph{attained sums} on valid
words, allowing a one-to-one renaming. Merging values is outside
the model unless the resulting tag also has this form. A joint
table on two differences need not split this way.

Suppose that the weights are periodic with period $p$, units modulo
$q$, and all equal modulo $b$. Define
\begin{equation}\label{eq:rate}
       \lambda=\min_{1\le u<a}\frac1p
                    \sum_{i=1}^p\res{u w_i}{a}.
\end{equation}
Even a nonunit $u$ is allowed. All costs in the sum are positive.
For instance for $a=9$, $b=1$ and period $1,4,7$, multiplication
by three gives $3,3,3$, whereas the smallest average over units
is four.

\begin{theorem}\label{thm:periodic}
For any sequence of targets $t_n$, let $m_n$ be the minimum size
of a correct tag of form~\eqref{eq:arbitrary} on $\C_{t_n}$.
Then
\[
                        \lim_{n\to\infty}\frac{m_n}{n}=\lambda .
\]
The alphabet and period are fixed. The output groups and tables
may vary with $n$.
\end{theorem}

For the decimal check, $a=5$, $b=2$. Scaling by two gives
costs $2,1$, so $\lambda=3/2$. This is a rate in labels.
The bit count grows logarithmically. The limit alone gives
no lower bound at length thirteen.

\paragraph{Upper bound.}
Choose a minimizing $u$ in~\eqref{eq:rate} and take
$h_i=\res{u w_i}{a}$. Theorem~\ref{thm:lift} gives at most
$H=\lambda n+O(1)$ outputs. Multiply the tag by $a$ and work in
$\Z_{aH}$. This multiplication is injective on $\Z_H$ with the
indicated codomain. By~\eqref{eq:diff}, up to a constant the new
tag has form~\eqref{eq:arbitrary}. Indeed $g_i$ is the least
residue of the difference, except for a descending tie, when $y$
specifies that the value should be $a$.

\paragraph{Plan of the lower bound.}
There are two counts. One limits the number of different increments
the tables can use. The other assigns disjoint sets of group elements
to disjoint intervals of the word. Passing to long sequences of
tables, the first count gives an ordered integer coordinate and a
finite group of ties. We prove that the mean increments have a forced
order. The second count then gives the constant in~\eqref{eq:rate}.

\subsection{Two tests from a shift}

Fix $y$ with all entries zero except possibly the first, which
is chosen to satisfy the check modulo $b$. In the primary alphabet
the only restriction left is the check modulo $a$. Drop the index
$y$ and normalise each table to vanish at zero. Adjoin a check
coordinate to the output group $G$. Set
\[
 U_i=\sum_{k\le i} w_k,\qquad
 F_i(d)=(U_i d,f_i(d))\in\Z_a\times G,\qquad
 b_i(d)=F_i(d)-F_{i-1}(d).
\]
Here $d\in\Z_a$, $F_0=0$ and $\pi$ denotes projection to $\Z_a$.
In particular $\pi b_i(d)=w_i d$. Write
$B_i=\{b_i(d):d\in\Z_a\}$ and
$S([l,r])=\sum_{i=l}^{r} B_i$, with $S(\varnothing)=\{0\}$.
All intervals used for shifts are inside $[2,n-2]$.

\begin{lemma}\label{lem:twotests}
For $[i,j]\subset[2,n-2]$ and $e_i,\ldots,e_j\in\Z_a$,
\begin{enumerate}
\item $\sum_{k=i}^j b_k(e_k)=0$ implies $e_i=\cdots=e_j=0$.
\item If $e_i=e_j=d\ne0$, then for every $v\in\Z_a$,
\begin{equation}\label{eq:deftest}
 \sum_{k=i}^j b_k(e_k)\ne
 \sum_{k=i}^j \big(b_k(d)+b_k(v)-b_k(d+v)\big).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Use two words that on $[i,j]$ read $z_i,\ldots,z_j$ and
$z_{i+1},\ldots,z_{j+1}$ in their primary residues, with
$z_{k+1}-z_k=e_k$. The common exterior letters allow independent
choices of $v=z_i-r_{i-1}$ and $w=r_{j+1}-z_{j+1}$. These
prescriptions are compatible even for $i=j$. The difference of
the sums of the augmented tables, first word minus second, is
\begin{align*}
 \sum_{k=i}^j b_k(e_k)
 &+ F_{i-1}(e_i)+F_{i-1}(v)-F_{i-1}(v+e_i)\\
 &- F_j(e_j)-F_j(w)+F_j(w+e_j).
\end{align*}
If this vanished, then the checks would agree modulo $a$, by
$\sum U_i(r_{i+1}-r_i)=U_n r_n-\sum w_i r_i$ where the sum on
the left ends at $n-1$. The common primary residue at position $n$
is free to enforce the target. Its endpoint contribution cancels.
The secondary string is constant throughout the shift. Thus, if
some $e_k\ne0$, the words would be distinct, confusable, and
equally tagged. Taking $v=w=0$ proves the first assertion. Taking
$w=v$ and equal end steps proves the second by telescoping.
\end{proof}

\paragraph{Why the second test matters.}
Consider the even digits, target zero, $a=5$, $n\ge8$ and
weights $1,3$ alternately. Try $G=\Z_{5n}$ and
\[
 f_i(d)=\sum_{k\le i}\res{w_k d}{5},\qquad c(r)=-U_n\res{r}{5}.
\]
Reduction modulo five gives zero for every valid word, so the
trial rule uses at most $n$ values. Every nontrivial first-test
sum has second coordinate between 1 and $4n$, hence is nonzero.
Yet on slots 3 through 6, with $e=(2,1,4,2)$ and $v=4$, both
sides of the forbidden equality in~\eqref{eq:deftest} have
projection zero and second coordinate 10. For instance
\word{0602828000004} and \word{0628248000004} share the trace
\word{062828000004} and both give 60 modulo 65 under the trial rule.

By the first test, choosing one nonzero entry per interior
position gives a zero-sum-free sequence. Inverse theorems such as Lev's~\cite[Theorem~1]{levsum}
give structural information about such a sequence when it has
only linearly many subset sums. As the example shows, control
of these sums alone misses an obstruction at the two boundaries.

\paragraph{Two counts.}
We use the Scherk--Kemperman inequality \cite[Theorem~1.3]{scherk}.
If $A,B$ contain zero and $A\cap(-B)=\{0\}$, then
$|A+B|\ge |A|+|B|-1$. In particular the first test permits
adding the quantities $|S(I)|-1$ over disjoint blocks $I$ as a
lower bound on the number of nonzero sums. Indeed zero has only
the all-zero representation in any union of these blocks. Fill
gaps with zeroes and apply the inequality successively. This observation applies to arbitrary disjoint sets of
indices as well.

Fix $d\ne0$ and define $Q_i=F_i(d)+F_i(-d)$. For $I=[l,r]$ put
\begin{align}
  L_d(I)&=\bigcup_{i=l}^r
       \big(Q_{i-1}+b_i(d)+S([i+1,r])\big),\nonumber\\
  R_d(I)&=\bigcup_{j=l}^r
       \big(Q_j-b_j(d)-S([l,j-1])\big),\nonumber\\
  J_d(I)&=L_d(I)\cap R_d(I).\label{eq:pack}
\end{align}
The cardinality of $J_d(I)$ depends only on the increments in $I$.
Subtract $Q_{l-1}$ from both sets and use
$Q_i-Q_{i-1}=b_i(d)+b_i(-d)$.

\begin{lemma}\label{lem:packing}
If $I$ lies strictly before $I'$, then
$L_d(I)\cap R_d(I')=\varnothing$. Consequently the sets
$J_d(I)$ for disjoint blocks are pairwise disjoint.
\end{lemma}
\begin{proof}
An equality between a left and a right expression would give
$\sum_{k=i}^j b_k(e_k)=Q_j-Q_{i-1}$ with $e_i=e_j=d$.
Choose the intermediate arguments from the two sums and put
zeroes in the intervening gap. This contradicts~\eqref{eq:deftest}
with $v=-d$.
\end{proof}

\subsection{Counting used labels in a possibly larger group}

Take a sequence of correct rules for which $am/n\to C<\infty$,
where $m$ denotes the number of outputs used at length $n$.
It suffices to prove $C\ge a\lambda$ for every such sequence,
including subsequences of lengths tending to infinity.

\begin{lemma}\label{lem:periodgroup}
There is a subgroup $H\le\Z_a\times G$ with $|H|\le am$ that
contains the images of all but $O(1)$ of the tables $F_i$.
\end{lemma}
\begin{proof}
Let $D_i=F_i(\Z_a)$, let $V=D_2+\cdots+D_{n-2}$ and let $H$
be its stabiliser under translation. Each fibre of $V$ over
$\Z_a$ has size at most $m$. In fact, fix the final residue and
the difference at $n-1$ to be zero. A single choice of the first
difference takes every element of that fibre to the target, since
$U_1$ is a unit. The differences and endpoint determine a word.
Hence $|H|\le |V|\le am$.

Write $h=|H|$. In the quotient by $H$ the sum has trivial
stabiliser. For any partition into groups of summands, write
$X_1,\ldots,X_r$ for their grouped sums. Kneser's theorem
\cite{kneser,scherk}, applied in the quotient, gives
\[
  \frac{|V|}{h}\ \ge\ 1+
           \sum_{j=1}^r\left(\frac{|X_j+H|}{h}-1\right).
\]
The two-set bound iterates because a period of a partial sum is
also a period of the full sum. The entries
$F_i(1)$, $2\le i\le n-2$, are distinct by the first shift test
on the intervening interval.

Suppose $h$ stays bounded along a subsequence. In the quotient
each of these entries occurs at most $h$ times. For any fixed
$t$ greedily take disjoint groups of $t$ entries with $2^t$
distinct subset sums. A choice of $j$ entries forbids at most
$3^j$ next values, namely differences of subset sums.
Thus at most $h3^t$ indices remain ungrouped. Each complete
group contributes at least $2^t-1$ to the lower bound on $|V|/h$.
Choosing $t$ large contradicts $|V|\le am=O(n)$. So $h\to\infty$.

Kneser's bound with individual tables now leaves $O(n/h)=o(n)$
exceptions to $D_i\subset H$, since all tables contain zero.
By distinctness $h\ge n-o(n)$. Applying the individual bound
again leaves only $O(1)$ exceptions.
\end{proof}

Call a position good if it is in $[2,n-2]$ and both $D_{i-1},D_i$
are contained in $H$. For any disjoint intervals of good positions
we have
\begin{equation}\label{eq:twoest}
  \sum_I (|S(I)|-1)\le am,\qquad \sum_I |J_d(I)|\le am .
\end{equation}
Indeed, use the two preceding counts inside $H$. All but $O(1)$
positions are good.

\subsection{The distribution seen from a random position}

We give details of the limiting argument since both the tables and
their groups vary. No randomness is assumed in the encoder or in
the error. A random position serves only to average finite counts.

\newpage
\begin{lemma}\label{lem:local}
After passing to a subsequence there are a countable abelian
group $\Gamma$ with a homomorphism $\pi:\Gamma\to\Z_a$ and a
stationary sequence of increment tables $b_i:\Z_a\to\Gamma$,
$i\ge1$, carrying the cyclic weight phase, with the following
properties almost surely.
\begin{enumerate}
\item $b_i(0)=0$ and $\pi b_i(d)=w_i d$, where the weights start
at the sampled phase and then repeat in order.
\item Both tests of Lemma~\ref{lem:twotests} hold on every
finite interval.
\item With $S_k=S([1,k])$ and $J_{d,k}=J_d([1,k])$ computed by
taking $Q_0=0$ in~\eqref{eq:pack},
\begin{equation}\label{eq:means}
   \mathbb E(|S_k|-1)\le Ck,\qquad
   \mathbb E|J_{d,k}|\le Ck \quad(d\ne0).
\end{equation}
\end{enumerate}
The distributions of the uniformly sampled finite blocks converge
for each fixed block length, with the truth of finitely many fixed
integer relations between their entries preserved in the limit.
\end{lemma}

\begin{proof}
For each length assign names $1,2,\ldots$ to the nonzero entries
of the good tables $b_i$, in order of decreasing total frequency.
Use a special symbol for a position that is not good. Unused names
represent zero. For a fixed column $d\ne0$, consider entries with
names greater than $K$. Each name occurs at most $(a-1)n/K$
times. Take disjoint groups of $t$ entries with $2^t$ distinct
subset sums as in Lemma~\ref{lem:periodgroup}. Each group costs
at least $2^t-1$ nonzero sums by the first shift test and the
Scherk--Kemperman inequality, even if its indices are not consecutive.
When no further group can be formed, at most $3^t$ names remain.
The proportion of positions under consideration is at most
\[
           \frac{am}{n}\frac{t}{2^t-1}
                   +\frac{(a-1)3^t}{K}.
\]
Taking $t$ large and then $K$ large makes this arbitrarily small.
There are only $a-1$ columns. Thus the names in any fixed number
of sampled positions have uniformly small tails.

By diagonal selection, make the projection of each name and the
truth of each integer relation on finitely many names eventually
constant. Quotient the free abelian group on the names by the
relations eventually true. This is $\Gamma$ and the projections
descend to it. Independently of the size of the groups before passage
to the limit, every fixed finite list of equalities and inequalities
among sums of named entries is eventually decided correctly in
$\Gamma$.

Read the finite list of tables cyclically from a uniformly chosen
position, recording the weight phase. By further diagonal selection
take limits of the probabilities of every specified finite string
of names and phases. The tail bound ensures that the masses sum to
one at each length and that the distributions are consistent. They
give a stationary sequence on a countable alphabet. For example,
one can construct it by successively subdividing the unit interval
into intervals of the prescribed prefix probabilities. The special
symbol and the break at the end of the finite list have probability
tending to zero in each fixed window. This proves the first two
properties, by the stabilisation of relations and countability.

For fixed $k$, sum~\eqref{eq:twoest} over the $k$ possible offsets
of disjoint length-$k$ blocks, keeping only good blocks without a
wrap. Every eligible starting position occurs once. Divide by $n$
and pass to the limit. The two counts for a fixed block are bounded
in terms of $a,k$ alone, and each requires just finitely many
relations between its entries. This proves~\eqref{eq:means}.
\end{proof}

\subsection{The ordered coordinate}

We work with the stationary sequence just constructed. We use the
pointwise ergodic theorem in its stationary, possibly nonergodic,
form~\cite[Sec.~6.2]{birkhoff}. Thus for an integrable function of
the sequence its successive averages converge almost surely to its
conditional expectation on the invariant events. The frequencies
below may depend on the sample.

\begin{lemma}\label{lem:rankone}
Almost surely the group generated by the entries that occur in a
sample is isomorphic to $\Z\oplus F$ for a finite abelian group $F$.
The integer coordinate can be oriented so every $b_i(d)$ with
$d\ne0$ has strictly positive height.
\end{lemma}
\begin{proof}
A type specifies one table and its weight phase. Each type has
an almost sure limiting frequency $\rho_T$. Almost surely every
type that occurs has positive frequency. Indeed the event
$\rho_T=0$ is invariant and the probability that a given position
has type $T$ on this event is zero, by conditional expectation.
Use countability of types and positions. The sum of the
$\rho_T$ is one almost surely by conditional monotone convergence
applied to the type indicators. Also by Fatou's lemma
and~\eqref{eq:means},
\[
         Z=\liminf_{k\to\infty}|S_k|/k
         \quad\text{is finite almost surely, with }\mathbb E Z\le C .
\]

Fix such a sample. Take a nonzero entry $x$ in a type of frequency
$\rho>0$. It has infinite order by the first shift test and
repetition. In the group generated by this sample modulo $\langle x\rangle$,
consider the monoid of nonnegative sums of the entries. If it has
at least $r$ elements, fix expressions for $r$ such coset
representatives. For large $k$ each can be formed using distinct
positions of $[1,k]$, since every required type has positive
frequency. In each case at least $\rho k/2$ further copies of $x$
are available. Thus $Z\ge r\rho/2$. This bounds the monoid,
which as a finite submonoid of a group is a group. Hence
$\langle x\rangle$ has finite index in the group of the sample.

The structure theorem for finitely generated abelian groups now
gives $\Z\oplus F$. Every nonzero entry has infinite order. If
two had heights of opposite sign, a positive combination would lie
in $F$ and a multiple would vanish. The necessary copies occur at
distinct positions, contradicting the first shift test. This fixes
the common positive orientation.
\end{proof}

Write $\ell$ for the oriented integer height. For a type $T$ let
$M_T$ be its maximum entry height, and put $R=\sum_T\rho_T M_T$,
summing over the occurring types.

\begin{lemma}\label{lem:intervals}
Almost surely $R$ is finite and
\[
  \frac1k\sum_{i=1}^k\max_d\ell b_i(d)\longrightarrow R,\qquad
  \frac1k\sum_{i=1}^k\ell b_i(d)\longrightarrow A_d .
\]
For rational $0\le \alpha<\beta\le1$ let $I_k$ consist of the
indices $\lfloor\alpha k\rfloor+1,\ldots,\lfloor\beta k\rfloor$.
For any $\epsilon>0$ and all sufficiently large $k$, $S(I_k)$
contains every element of $\Z\oplus F$ at integer heights between
\[
           \epsilon k \quad\text{and}\quad
                 \big((\beta-\alpha)R-\epsilon\big)k .
\]
The same conclusion holds after omitting either or both endpoints
of $I_k$.
\end{lemma}
\begin{proof}
Take finitely many occurring types whose entries generate the
sample group. Such a choice exists by finite generation. Select
a positive-height entry $x$ of one of these types. Every coset modulo
$\langle x\rangle$ has a representative that is a nonnegative
sum of the selected entries, by finiteness of the quotient.
By reserving boundedly many occurrences of these types and
sufficiently many further copies of $x$, their sumset contains
every element at heights in an interval $[c,c+D]$. First fix $D$ larger
than all the selected maxima. Take $c$ at least the largest
representative height. Each desired element lies above a
representative in its own coset by a nonnegative multiple of $x$.
There are only finitely many elements to cover in this interval.

The finite reservations fit in $I_k$ for large $k$, even with its
ends removed. For each remaining position of a selected type, use
zero or an entry of maximum height. As every torsion coordinate
was present at every height in the interval, this extends its upper
end by the maximum without a gap. Hence the full interval extends
to
\[
         (\beta-\alpha)k\sum_{T\ {\rm selected}}\rho_T M_T+o(k).
\]
Taking the full prefix and exhausting the occurring
types gives $Z\ge |F|R$, so $R$ is finite. For any prescribed
$\epsilon$ one can now take a finite generating selection with
omitted contribution below $\epsilon/2$. This gives the asserted
intervals, simultaneously for rational endpoints by countability.

For the assertion about averages, the subgroup generated by an
infinite sample is almost surely shift invariant, since all its
types recur. There are only countably many possible finitely
generated subgroups of $\Gamma$, each with two orientations of
its primitive height map. Both the subgroup and the orientation
specified by the recurring types are shift invariant almost
surely. Condition on each such oriented subgroup of positive
probability, so that the height map is fixed.
The mean of the first maximum is then the conditional mean of
$R$, by summing $M_T$ times the expected frequencies, using
nonnegativity. It is finite since $\mathbb E Z\le C$. Applying
the pointwise ergodic theorem to the maximum and to each entry
height gives the claimed limits. The limit for the maximum is
$R$ by conditional expectation on the invariant events.
\end{proof}

\subsection{Mean heights and the lower bound}

\begin{lemma}\label{lem:order}
Almost surely the $A_d$, $d\in\Z_a$, are distinct. If $s$ has
the smallest positive mean, then $s$ generates $\Z_a$ and
\[
          A_{js}\ge j A_s\quad(1\le j<a),\qquad |F| A_s\ge\lambda .
\]
\end{lemma}
\begin{proof}
For $u\ne v$ the partial sums of $b_i(u)-b_i(v)$ are distinct.
Indeed use constant steps $d=u-v$ and boundary argument $v$
in~\eqref{eq:deftest} on any interval. If $A_u=A_v$, the heights
of the first $k$ partial sums would all lie in $[-o(k),o(k)]$,
by convergence of their averages to zero. This accommodates
only $o(k)$ elements since $F$ is finite, a contradiction.

We have $A_0=0$ and $1\le A_d\le R$ for $d\ne0$. For every such
$d$ and any $v$,
\begin{equation}\label{eq:meangap}
                A_d+A_v-A_{d+v}\notin(0,R).
\end{equation}
Otherwise, in~\eqref{eq:deftest} on $[1,k]$, prescribe the two
end steps $d$. After subtracting them from the right side, the
remaining height divided by $k$ would still tend to a value
strictly between zero and $R$. The last step has height $o(k)$
by convergence of the averages of maxima. Lemma~\ref{lem:intervals}
supplies the required internal sum, including its torsion
coordinate, which is forbidden.

Use $d=s$ in~\eqref{eq:meangap}. For $v\ne0$ and $s+v\ne0$ the
alternative $A_{s+v}\le A_s+A_v-R\le A_s$ is impossible, by
minimality and distinctness. Thus adding $s$ increases the mean
by at least $A_s$ until reaching zero. A coset outside
$\langle s\rangle$ would give a strictly increasing cycle.
This proves the assertion about $s$ and its multiples.

The projection $\pi$ of the sample group onto $\Z_a$ is surjective
since $w_i$ is a unit. Put $h=|\pi(F)|$, a divisor of both $|F|$
and $a$. If $h=a$, then $|F|A_s\ge a>\lambda$. Otherwise reduce
the projection modulo $a/h$ to kill $F$. The image of the positive
generator of the free factor is a unit $g$ modulo $a/h$. For every
$i$,
\[
       \ell b_i(s)\equiv g^{-1}s w_i\pmod{a/h}.
\]
Multiply the least residues by $h$. This gives the costs in
\eqref{eq:rate} for $u=h\res{g^{-1}s}{a/h}$, which lies between
one and $a-1$. Averaging over the periodic weights proves
$|F|A_s\ge h A_s\ge\lambda$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:periodic}]
Fix any $d\ne0$. Set $D=A_d+A_{-d}$. Lemma~\ref{lem:order}
gives $D\ge a A_s$, since $d=js$ and $-d=(a-j)s$ for some
$1\le j<a$. We claim that
\begin{equation}\label{eq:fill}
                \liminf_{k\to\infty}|J_{d,k}|/k\ \ge\ |F|D
                \quad\text{almost surely}.
\end{equation}
In~\eqref{eq:pack} with $Q_0=0$, the height of
$Q_{\lfloor\theta k\rfloor}$ divided by $k$ tends to $\theta D$
for any fixed $0<\theta<1$. Every individual step among the first
$k$ has height $o(k)$ uniformly. Indeed the partial sums of the
maxima are $Rj+o(j)$ by Lemma~\ref{lem:intervals}, so their
successive differences are $o(j)$ and their running maximum
up to $k$ is $o(k)$.

For rational $0<\theta<1$, take $i=\lfloor\theta k\rfloor+1$ in
the left set. The lemma on the remaining suffix shows that the
left set contains all torsion coordinates at heights which, after
division by $k$, lie in any fixed compact subinterval of
\[
                   (\theta D,\ \theta D+(1-\theta)R).
\]
Similarly, taking $j=\lfloor\theta k\rfloor$ in the right set
gives every compact subinterval of
\[
                   (\theta D-\theta R,\ \theta D).
\]
Each collection of open intervals covers $(0,D)$. For any point
$x$ choose $\theta$ just below $x/D$ for the left collection
and just above it for the right. Cover $[\epsilon,D-\epsilon]$
by finitely many smaller intervals whose closures lie inside
members of each collection. Thus the intersection contains all
elements at the corresponding integer heights for large $k$.
Letting $\epsilon$ decrease to zero proves~\eqref{eq:fill}.

Finally, Fatou's lemma and~\eqref{eq:means} give
\[
       C\ \ge\ \mathbb E(|F|D)\ \ge\ a\,\mathbb E(|F|A_s)
                       \ \ge\ a\lambda .
\]
This proves the lower bound on the number of used labels.
\end{proof}

\subsection{Stability for the alternating weights}

For alternating decimal weights the limiting argument also forces
the form of the increments on most fixed-length windows. Here we
state the result for the restriction to all even digits at target
zero. Use the actual weights $w_i=1,3$ alternately and
$h_i=\res{2w_i}{5}=2,1$ alternately. The following claim specifies
a local pattern, allowing the group element to vary from window
to window.

\begin{corollary}\label{cor:stability}
Suppose correct rules of form~\eqref{eq:arbitrary} use at most
$(3/2+o(1))n$ labels. Fix a positive integer $k$.
For all but $o(n)$ starting positions of length-$k$ windows in
$[2,n-2]$, there is an element $z\in\Z_5\times G$ with
$\pi z\ne0$ such that throughout that window
\begin{equation}\label{eq:stable}
           b_i\big(j(2\pi z)\big)=j h_i z,\qquad 1\le j\le4 .
\end{equation}
The order of $z$ can additionally be required to exceed any
prescribed fixed bound.
\end{corollary}
\begin{proof}
In any limiting law the inequalities in the last display of the
proof of Theorem~\ref{thm:periodic} are equalities for all $d\ne0$.
In particular $|F|A_s=3/2$ almost surely. Since $A_s\ge1$ this
forces $|F|=1$. Identify the sample group with $\Z$ by its height
and let $z$ correspond to one. The unique minimizing multiplier
is two, so $s=2\pi z$. The lower bound $\ell b_i(s)\ge h_i$ has
zero average slack. By stationarity and integrability equality
holds at every position almost surely. Also $A_{js}=j A_s$ for
$j=1,2,3,4$, by equality in the bounds on $D$ for each pair.

Fix $j\in\{2,3,4\}$ and write
\[
     Z_i=\ell\big(b_i(s)+b_i((j-1)s)-b_i(js)\big).
\]
Both $s$ and the oriented height map are invariant under the
shift almost surely. Hence $(Z_i)$ is stationary and integrable.
These integers are multiples of five with sample average zero,
so their expectation is zero by the pointwise ergodic theorem.
From any fixed start,
the sum over every sufficiently long interval is nonpositive.
In fact a positive sum would be at least five and sublinear in
the interval length. To realise it in~\eqref{eq:deftest} with
$d=s$ and $v=(j-1)s$, pay at most four at the two ends and
use steps $s$ at as many interior positions with $h_i=1$ as
needed, with zeroes elsewhere. There are asymptotically half
the interval length such positions, and each supplies exactly
one. Since the sample group is torsion-free of rank one, the
realised height would give equality in~\eqref{eq:deftest}.
This is impossible.

If $\Pr(Z_1>0)>0$, there is a fixed $L$ for which with positive
probability $Z_1>0$ and every sum starting there of length at
least $L$ is nonpositive. By the pointwise ergodic theorem such
starts have positive limiting frequency on a set of positive
probability. Select them greedily with spacing at least $L$.
They still have positive lower density. For consecutive
selected starts $u<v$, the sum from $u$ through $v$ is
nonpositive while $Z_v\ge5$. Thus the partial sum just before
$v$ is at least five smaller than the one just before $u$.
Positive lower density contradicts zero average. Thus
$Z_i\le0$ almost surely and its zero expectation gives $Z_i=0$.
Induction on $j$ proves~\eqref{eq:stable} in the limit.

Every fixed-length window containing both phases has $z$ among
its entries, at a position with $h_i=1$. The property, including
any fixed lower bound on its order, can therefore be tested by
finitely many relations on the names. It passes to the finite
windows with probability tending to one. Length one follows by
enlarging the window to length two. A contrary subsequence with
a positive proportion of failures would admit the same limiting
argument, proving the assertion.
\end{proof}

\section{The finite case of GTIN-13}\label{sec:finite}

The limit in Theorem~\ref{thm:periodic} gives no rounding rule
for a specific length. Here we determine the finite minimum for
the same class of tags at length thirteen.

\subsection{Independent tables on the forward differences}
\label{sec:difflookup}

For a decimal word let $b$ now denote its full parity pattern,
$r_i$ the residue of $x_i$ modulo five and
$d_i=r_{i+1}-r_i\in\F_5$. Choose a finite abelian group $G$
and consider the tag
\begin{equation}\label{eq:dtab}
              c_b(r_{13})+\sum_{i=1}^{12}f_{b,i}(d_i).
\end{equation}
All thirteen tables are arbitrary. Each parity pattern may select
an entirely different set of tables. This also accommodates
additive homomorphisms of any individual residue, since every
residue is the endpoint minus a sum of differences.

For $\alpha\in\F_5^\times$ let $T_\alpha$ denote~\eqref{eq:tag}
using $r_i^\alpha=\res{\alpha r_i}{5}$ in both the order and
the sum. Multiplication by $\alpha$ in the primary coordinate,
with parity fixed, is a permutation of the decimal alphabet
preserving the zero check and confusability. Put
\[
        g_i=r^\alpha_{i+1}-r^\alpha_i+5\delta(x_i,x_{i+1}),
\]
where the comparison also uses this order. Thus $g_i$ is the least
residue of $\alpha d_i$ except that zero is replaced by five
for a descending tie. The table knows the parity bits and can
test this case.

\begin{theorem}\label{thm:dtab}
Among correct tags of the form~\eqref{eq:dtab} for the GTIN-13
check equation, the minimum number of values attained is twenty.
The lower bound already holds on the five even digits. On that
alphabet all minimizing partitions are given, up to renaming the
outputs, by the sixteen choices
\begin{equation}\label{eq:endmod}
    T_\alpha-\epsilon_L[g_1\ge3]+\epsilon_R[g_{12}\ge3]\pmod {20},
    \qquad \epsilon_L,\epsilon_R\in\{0,1\}.
\end{equation}
All sixteen formulas work on decimal words as well. The classification
concerns their restriction to the even alphabet.
\end{theorem}

\begin{proof}[Attainability and distinctness. Converse in Appendix~\ref{app:dtab}]
Multiplying by five and working in $\Z_{100}$ gives a tag of
the required form by~\eqref{eq:diff}, including the endpoint
table $c_b(r_{13})=-20r^\alpha_{13}$.
Consider a distinct confusable pair differing on slots
$i,\ldots,j$ as in Lemma~\ref{lem:path}, with $i<j$.
The positive representative $D$ of the ordinary lift difference
lies strictly between zero and twenty. By~\eqref{eq:path} it
consists of the step contributions $h_k e_k/5$ on the shifted part,
where $e_k=g(z_k,z_{k+1})$, and a contribution of either zero or
the full cost on each exterior part. Here $g$ denotes the two-letter
forward distance, including ties. The complementary contributions
sum to $20-D$.

Suppose the left correction decreases $D$ by one. If $i=1$, the
first step has $e_1\ge3$ and contributes at least $6/5$.
If $i=2$, the distance across the left boundary in the first
word is at least three while the other is at most two.
The first distance plus $e_2$ minus the second distance is
therefore positive, so the left exterior contributes its
full cost two. For $i>2$ the correction cannot change.
If the correction increases $D$, the same cases contribute
at least $6/5$ or two to $20-D$, since $e_1\le2$ or the left
exterior contributes zero to $D$.

At the right end suppose that the correction decreases $D$.
If $j=13$, the last comparison of the second word has
$e_{13}\ge3$, contributing at least $6/5$ to $D$.
If $j=12$, let $c$ be the common last letter. The quantity
\[
 e_{12}+g(z_{13},c)-g(z_{12},c)=5s
\]
is positive, since the second boundary distance is at least
three and the first at most two. Hence the exterior contributes
two. If instead the correction increases $D$, then $e_{13}\le2$
in the first case, or $s=0$ in the second, giving the same
respective bounds for $20-D$. For $j<12$ nothing changes.

The contributions used at the two ends are disjoint. Thus even
if both corrections act, the adjusted difference stays strictly
between zero and twenty.

For the range and the partition count, stay on even digits.
Write $D_i=\res{\alpha d_i}{5}$ and $R=r^\alpha_{13}$.
Any $D_1,\ldots,D_{12},R$ specify a unique even word by backward
subtraction. The check is $\sum_{i=1}^{12}P_iD_i=0\bmod 5$,
since $P_{13}=20$ and $\alpha$ is a unit. On such words
the tag is
\[
  \frac{1}{5}\sum_{i=1}^{12}P_iD_i-4R
      -\epsilon_L[D_1\ge3]+\epsilon_R[D_{12}\ge3]\pmod {20}.
\]
Unlisted differences in the following examples are zero.
Take $D_3=u$ for $0\le u\le3$ and any $R$. As $P_3=5$,
the values $u-4R$ run through all twenty residues.

A partition records precisely which inputs have equal labels.
To recover $\alpha$ from it, prescribe the \emph{unscaled}
$d_3=t$ and $r_{13}=-t$ for $t\in\F_5^\times$. The label is
$5\res{\alpha t}{5}-20$ modulo twenty. This word is in the
class of the all-zero word exactly when $\alpha t=4$ in $\F_5$.
With $\alpha$ now known, compare $(D_1,D_2)=(3,3)$ to $D_3=3$,
both at $R=0$. Their labels are $3-\epsilon_L$ and 3. Finally
compare $(D_4,D_{12})=(1,3)$ at $R=0$ to the constant word at
$R=2$. Their labels are $12+\epsilon_R$ and 12. Both switches
are therefore determined by equality alone.
\end{proof}

\section{How far can a clique lower bound go?}\label{sec:clique}

A trace with $n$ completions gives a clique of size $n$. In principle
a larger clique could use a different trace for each pair. A clique is
also called an anticode of diameter at most one for the fixed-length
Levenshtein metric. Bar-Lev, Etzion and Yaakobi~\cite{anticode} study
such anticodes on the unrestricted alphabet. The following structure
argument accounts for a fixed checksum.

\begin{lemma}\label{lem:hist}
Let a family of length-$n$ words on any finite alphabet be pairwise
confusable. A histogram records the counts of each symbol in one word.
If the family has at least two distinct histograms, all of them
are of one of the forms
\[
           B+e_a\quad (a\in S),\qquad\text{or}\qquad
           C-e_a\quad (a\in S),
\]
where $B,C$ have total counts $n-1,n+1$ respectively and $e_a$
is a unit vector. If $|S|\ge4$, in the first case all words have
one common deletion trace, and in the second they have one common
one-symbol supersequence.
\end{lemma}
\begin{proof}
Fix a histogram $h$. Each other histogram is $h+e_i-e_j$ with
$i\ne j$. Two different such changes must have the same positive
index or the same negative index. Otherwise their difference cannot
be a single transfer of one unit. If two share a positive index
and differ in their negative indices, every other change must have
that positive index. The opposite case is symmetric. This proves
the two alternatives, including the case of only one change.

Suppose $|S|\ge4$. For a word of type $a$ the intended operation
is to delete one $a$ in the first case or insert one $a$ in the
second. Two words of different types $a,c$ admit these operations
with a common result. In the first case this follows by counting
letters in a common trace. In the second use a shared one-letter
supersequence and count its letters.

For two distinct symbols $u,v$, retain only occurrences of $u,v$,
in order. All words with type outside $\{u,v\}$ give the same
two-symbol projection. Indeed, words of different such types admit
a common result without altering this projection, and a second
outside type is available to compare words of the same type.
Call this projection the target for $\{u,v\}$.

Fix a word of type $a$. Only the projections $\{a,b\}$ can require
adjustment. For each $b\ne a$, the choices of operation producing
the target form an interval. For deletion, index the copies of $a$
in the word. The choices giving one fixed projected result form a
run of $a$'s in the projection, hence an interval of copy indices.
For insertion, the possible gaps in the projection form an interval.
The map from actual gaps to projected gaps is nondecreasing, so the
preimage is an interval too.

For any $b,d\ne a$, choose a type $c$ outside $\{a,b,d\}$. The
common result with a word of type $c$ achieves both projection
targets, so these two intervals intersect. Pairwise intersecting
finite intervals have a common point. Thus one operation achieves
all targets. The targets determine the result uniquely, since
numbering the copies of each letter in order fixes their pairwise
order both within and between letters. All words therefore have
the same result.
\end{proof}

\begin{theorem}\label{thm:clique}
For the alternating decimal weights $1,3$ in either phase, at any
target and any length $n\ge2$, the clique number of $G_t$ is exactly
$n$. The same conclusion holds for $q=5b$ with $5\nmid b$ when
unit weights agree modulo $b$ and alternate modulo five as a common
unit times $1,3$.
\end{theorem}
\begin{proof}
For $t\ne0$ take the all-zero trace. For $t=0$ take the trace
consisting of a one followed by zeroes. In the latter case the first
filling is $-w_2/w_1$, which differs from one since $w_1+w_2$ is
nonzero modulo five. Every later filling is nonzero. Thus all $n$
positions give distinct completions in either construction.

For the upper bound consider any clique. If it has at least four
histograms, Lemma~\ref{lem:hist} gives a common trace or supersequence.
A trace gives at most $n$ words since each gap has a unique filling.
In a length-$(n+1)$ supersequence, deleting two adjacent letters in
turn can give valid words only if those letters agree, since the
weight at the differing slot is a unit. Choose one deletion position per distinct output. The positions
are nonadjacent, giving at most $\lceil(n+1)/2\rceil\le n$ words.

In the other cases use the ordinary major index modulo $n$ with an
order chosen for this clique. With just one histogram the two deleted
letters in any common trace must coincide. With two or three histograms
write them as in Lemma~\ref{lem:hist}. Their varying letters in $S$
agree modulo $b$, since the ordinary letter sum modulo $b$ is fixed.
Thus they are distinct modulo five. Any three elements of $\F_5$
can be ordered in arithmetic progression. For instance, their
complement is a pair which an affine change can send to $3,4$.
Put these two or three letters consecutively in the order, in
progression modulo five.

If two words have equal major index modulo $n$, the path argument
at the start of Section~\ref{sec:ordinary} makes the connecting path
monotone. Equal endpoints then force identical words. With distinct
histograms the endpoints belong to $S$, so the whole path stays in
that block. Up to a common nonzero factor, the steps modulo five
have total one or two in one direction. There can be one unit step,
two unit steps or one double step. With weights 1 and 3 the
possible magnitudes of the integer sum are $1,2,3,4,6$ before
restoring the common factor. None is zero modulo five. This contradicts equal checks.
Thus the $n$ major-index values separate the clique.
\end{proof}

In particular the witness \word{123123123123} gives the strongest
possible clique bound, even allowing different witnesses for different
pairs. The order in the last part of the proof may depend on the
clique. It gives no global $n$-colouring.

\section{Implications, limitations and verification}

For one deletion or one insertion in a checksum-valid GTIN-13 string
we have proved
\[
           13=\omega(G_0)\ \le\ \chi(G_0)\ \le\ 20 .
\]
Thus 32 and 64 available states are both sufficient. The general
minimum could still be thirteen. A four-bit tag would need at most
sixteen states and would have to go beyond~\eqref{eq:dtab}. Each of the
sixteen \emph{partitions} of Theorem~\ref{thm:dtab} uses
twenty \emph{values}. Whether the graph admits a global colouring
with sixteen values remains open.

A fixed-width field takes five bits for twenty values and seven
for 65. Packing the fields saves 250\,000 bytes per million records
before any association or integrity overhead. Reserving one byte
per record removes the saving. A catalogue lookup or a rescan may
already resolve the ambiguity. The tag is useful when it can be associated
reliably with the damaged record without providing a way to retrieve
the original directly. The guarantee concerns the word, since the
error position within a run can be ambiguous. A second edit, a
substitution or a wrong tag can lead to incorrect recovery. No field
performance, deployment or standards change is claimed.

\newpage
\paragraph{Reproducibility.}
All numerical inputs are synthetic. The construction, the clique
bound and the periodic converse have analytic proofs.
The finite converse and classification in Appendix~\ref{app:dtab}
use two computational steps.
First enumerate prefixes through row 11 in all seventeen projected
groups. The search omitting both optional size bounds gives the
same expanded prefix set as the bounded search. Second, starting
from the 484 prefix representatives, check the last two rows
using explicit pairs of words. The second step alone cannot
establish completeness of the first.

The source archive includes \word{G01-R2} in \word{anc/}.
Use Python 3.9 or later and a C++17 compiler on a 64-bit Unix-like system.
From the extracted root choose one of the following commands.
\begin{flushleft}
\small\ttfamily
python3 -E -B anc/verify.py -{}-unpack calculations\\
python3 -E -B anc/verify.py\\
python3 -E -B anc/verify.py -{}-full
\end{flushleft}
\noindent
The first restores all files for inspection without compiling,
including eight C++17 sources from \word{anc/cpp\_sources.py}.
The second checks all stored types, repeats the prefix searches
for type~1 and reruns the terminal and incidence checks. The third
also regenerates all prefixes. For a resumable run add
\word{-{}-checkpoint replay} to the third command.
The restored \word{SHA256SUMS} has SHA-256 digest
\begin{center}
\small\ttfamily
60ac7d1a43ac19ba7e0bffbf8d2d4a27\\
88dbfb017e13adadb435cfcbc70a8bac
\end{center}

\paragraph{Counting collisions.}
As a check on the construction, we counted unordered pairs of
distinct originals \emph{with} a specified common trace. For each
of the sixteen rules there are $64\,260\,000\,000\,000$ such
incidences and zero equal-tag pairs. A pair with two different
traces is counted twice. One calculation follows
the opening and closing of a shift using both checks and modular
distances. A second, \word{run\_pairs.cpp}, fixes the first and last
disagreements, scores descents and letter terms on the shifted part
and its neighbours, and counts the remaining common exterior by
the unit check.
The score-difference histograms agree for the four switch settings
at $\alpha=1$. The second counter checks all four residue multipliers,
which permute words and traces while preserving the check.
Direct insertion into every trace checks the second calculation
at lengths three and five.

The denominator can also be obtained without either program. For
a uniform trace $y$, let $L_i$ be the check sum obtained by
duplicating $y_i$, for $1\le i\le12$. There are $1+K$ distinct
completions, where $K=\sum_i\ind{L_i\ne0}$ counts changes when
sliding the gap. Each $L_i$ is uniform and the $L_i$ are pairwise
independent. For $i<j$, the coefficient matrix of $(L_i,L_j)$
on column $i$ and any column outside $[i,j]$ has unit determinant
modulo ten. The outside coefficients agree and the coefficients
of $y_i$ differ by $w_{i+1}$. In the sole remaining case
$(i,j)=(1,12)$, columns 1 and 2 have determinant $4\cdot3-1=11$.
Thus summing $\binom{1+K}{2}$ over all traces gives
$10^{12}(12\cdot0.9+66\cdot0.81)$ as required.

\section*{Contributions and use of AI}
Adrián Castro set the research question and constraints, supplied
the thirteen-way example and preliminary 65-value scheme, and
directed the investigation. OpenAI Codex, including GPT-6 for this
revision, developed mathematical arguments, wrote and ran programs,
checked sources and generated the manuscript text. A separate
ChatGPT Pro session (displayed as 6.3 Astra Pro) examined an
earlier draft, ran computational checks and suggested the short
range and partition arguments. These were checked before inclusion.
There has been no independent human mathematical review or peer review.

\clearpage
\appendix

\section{Proof for nonlinear tables on single differences}\label{app:dtab}

It suffices for the converse in Theorem~\ref{thm:dtab} to fix
the all-even parity pattern. Each residue in $\F_5$ has one
even representative, so traces in this alphabet are literal
decimal traces. Write the words as $x\in\F_5^{13}$. Use $h_i=2,1,\ldots,2$ and
$P_i=\sum_{j\le i}h_j$. After normalisation the tag is
\[
           c(x_{13})+\sum_{i=1}^{12}f_i(d_i),
   \quad d_i=x_{i+1}-x_i,\quad c(0)=f_i(0)=0.
\]
Subtracting the value at zero from each table translates the tag
by one constant. The check on even digits is equivalent to
$\sum P_i d_i=0\bmod5$, since $P_{13}=20$.

\subsection{Reducing an unbounded group to a small group}

We give this reduction for an infinite family. Let $n=10k+3$,
$k\ge1$, work on the even digits and use $h_i=2,1,2,\ldots,2$.
Thus $P_n=15k+5$ vanishes modulo five. Take arbitrary separate
tables of the $n-1$ differences and the last residue, with each
entry at zero normalised to zero. Adjoin the check coordinate.
Let $L\le\F_5\times G$ be generated by $C=\{(0,c(a)):a\in\F_5\}$
and all the entries $F_i(d)=(P_id,f_i(d))$.
Write $D_i=F_i(\F_5)$ and $\pi:L\to\F_5$ for projection. This
map is onto since $P_1=2$. The sumset
\[
             S=C+D_1+\cdots+D_{n-1}
\]
contains in its zero fibre $S_0$ precisely the outputs used on
valid words, with a zero prepended. Indeed the differences and
the endpoint specify a word without further conditions.

\begin{lemma}\label{lem:saturation}
For these lengths, if the rule is correct and $m=|S_0|\le15k+5$,
then $|\ker\pi|=m$ and $|L|=5m$. In particular this conclusion
concerns the generated augmented group, regardless of the size of
the original output group $G$.
\end{lemma}
\begin{proof}
First, $c$ is injective. For $d\ne0$, all progressions
$x_i=a+(i-1)d$ are valid since $\sum h_i=0\bmod5$ and
$\sum(i-1)h_i=\tfrac{n-1}{2}\sum h_i$ by symmetry.
Progressions starting at $a$ and $a+d$ share a trace and
have identical differences. The endpoints range over all ordered
pairs of distinct residues as $a,d$ vary. This forces injectivity. Also if $P_j=0\bmod5$ then $j<n-1$ and
$f_j$ is injective. Use the same two progressions on the
\emph{first} $j$ letters and then a common suffix, adjusting
slot $n$ for the check. The difference strings agree except at
$j$. Choosing the nonzero step and the common entry in slot
$j+1$ allows any two entries of $f_j$ to be compared.

In each block of ten indices starting at $10t+1$,
$0\le t<k$, take these four disjoint pairs, adding $10t$
to both indices,
\[
           (1,8),\quad (2,5),\quad (4,7),\quad (6,9).
\]
Each gives 25 distinct sums. Indeed $P_i=P_j\ne0\bmod5$
in each pair. A repeated sum in $D_i+D_j$ would therefore
come from inputs $(a,b)$ and $(a+d,b-d)$ with $d\ne0$.
Use two segments of an arithmetic progression, shifted by one,
in slots $i+1,\ldots,j$. Their internal differences are all $d$.
Choose the common neighbours in slots $i$ and $j+1$ to give
the first word differences $a,b$ at $i,j$. The second then
has differences $a+d,b-d$ there. The common endpoint in position
$n$ can enforce the check, and the two words share a trace.
This contradicts properness.

Omit table $n-2$ to obtain $S'$. Since $P_{n-2}=2\bmod5$,
a fixed entry of this table translates any specified fibre of
$S'$ injectively into $S_0$. Every such fibre has size at most $m$. Thus $|S'|\le75k+25$.
The stabiliser of a set $X$ is $\{a:a+X=X\}$. Suppose
the stabiliser of $S'$ has size $r$ and projects to zero. Each of the $4k$ pair sums meets at least
$\max(5,\lceil25/r\rceil)$ of its cosets by projection and size.
Table $n-1$ meets at least five, one per projection. Applying
Kneser's theorem to the sum with the pairs grouped gives
\[
  |S'|\ge r\big(5+4k(\max(5,\lceil25/r\rceil)-1)\big).
\]
For $r=1,2,3,4$ the right side is $5r+96k$.
For $r\ge5$ it is at least $25+80k$. Both contradict the
upper bound, even for $k=1$ and $r=1$, where the bounds
are 101 and 100. As $\F_5$ has prime order, the stabiliser of
$S'$ projects onto it. This stabiliser is contained in the
stabiliser $J$ of $S$.

Write $h=|J\cap\ker\pi|$. Each coset of $J$ has $5h$ elements
and contributes $h$ to the zero fibre. Each of the $4k$ grouped
pairs meets at least $\lceil5/h\rceil$ cosets, and so do
$C$ and the $2k$ tables with $P_i=0\bmod5$, by injectivity.
Kneser's theorem gives
\[
     15k+5\ge m\ge h\big(1+(6k+1)(\lceil5/h\rceil-1)\big).
\]
For $h=1,2,3,4$ the respective lower bounds are
$24k+5$, $24k+6$, $18k+6$ and $24k+8$. Thus $h\ge5$.

Call one of the $n$ tables exceptional if its image is not
contained in $J$. As every table contains zero, Kneser's theorem
on the ungrouped sum gives at most $e=\lfloor(15k+5)/h\rfloor-1$
exceptions. Suppose $5\le h\le(15k+5)/2$. Choose a length-$(n-1)$
trace with one nonzero entry outside positions $i-1,i,i+1$ for every
exceptional difference table $i$. There is room since
$3e\le9k<n-1$. All $n$ completions are distinct. Away from the
nonzero entry all fillings are nonzero, and at that entry
the sum of two consecutive weights is nonzero modulo five.
Omit gaps $i,i+1$ for each exceptional difference table and
gap $n$ if the endpoint is exceptional. In the remaining
completions every exceptional difference is zero and an
exceptional endpoint is fixed. Their labels belong to one
coset of $J\cap\ker\pi$. At least $n-2e$ distinct labels would
have to fit in this coset of size $h$. Yet $n-2e>h$.
Indeed $h+2(15k+5)/h$ is convex, and its values at the
endpoints are below $n+2$ by $4k-2$ and $(5k-3)/2$,
respectively.

Hence $h>(15k+5)/2$ and $e=0$. All generators lie in $J$,
and $0\in S$, so $L=J=S$.
This proves the lemma.
\end{proof}

\paragraph{Why there are seventeen cases.}
At length thirteen let $m$ count values on the even words alone.
The trace consisting of a 6 followed by eleven zeroes has thirteen
distinct even completions by the single-marker argument above.
When testing a contender with at most twenty outputs we therefore
have $13\le m\le20$. Lemma~\ref{lem:saturation} applies with $k=1$.
We need the isomorphism types of the pairs $(L,\pi)$, with $|L|=5m$
and $\pi$ onto $\F_5$. An unused factor in the original group $G$
does not affect this pair.

Every primary component away from five lies in the kernel.
If $5\nmid m$, the 5-primary component is $\Z_5$ with projection
an isomorphism. If $m=15$ or 20, it is either $\Z_{25}$ or
$\Z_5^2$. A generator in the first case, or a basis in the second,
can be chosen with projection reduction modulo five or first
coordinate, respectively. Thus for each kernel type there is one
split product and, when $5\mid m$, one further choice with cyclic
5-primary component.

By the structure theorem for finite abelian groups the types at
a prime power $p^e$ are counted by the partitions of $e$. In
particular there are five choices at 16, two at the factor 9
of 18 and two at the factor 4 of 20. For $m=13,\ldots,20$
the resulting counts are
\[
        1,\ 1,\ 2,\ 5,\ 1,\ 2,\ 1,\ 4 ,
        \qquad\text{totalling }17.
\]
Only the all-even restriction has been used. This is not a bound
on the order of the ambient group of a decimal encoder.

\subsection{Testing a sequence of tables}

The following test uses only positions 1 through 11 for the
shift itself. Position 12 may be used for a right boundary and
position 13 is free to enforce the check. It applies for
$m=|\ker\pi|$ and does not depend on the endpoint table.
Set $F_0=0$ and write
\[
       \partial_d F_j(v)=F_j(v+d)-F_j(v),\qquad
       b_j(d)=F_j(d)-F_{j-1}(d).
\]
For a confusable pair differing by a shift on positions $i$
through $j$, let the two substrings be
$z_i\cdots z_j$ and $z_{i+1}\cdots z_{j+1}$. Write
$e_l=z_{l+1}-z_l$. A left exterior letter gives
$v=z_i-x_{i-1}$, and a right one gives $w=x_{j+1}-z_{j+1}$.
The difference of the table sums on the two words, first minus
second, is
\begin{equation}\label{eq:shiftlookup}
 \sum_{l=i}^{j} b_l(e_l)
 +F_{i-1}(e_i)-\partial_{e_i} F_{i-1}(v)
 +\partial_{e_j} F_j(w)-F_j(e_j).
\end{equation}
For $i=1$ the left correction vanishes. The two boundary arguments
are free, and the projection of this expression is
$\sum_{l=i}^j h_l e_l$. If it is zero, a common choice at
position 13 makes both words valid. Thus the group element in
\eqref{eq:shiftlookup} must be nonzero whenever some $e_l$ is
nonzero.

Let $A_k$ consist of zero and the possible expressions through
$k$, allowing any start $i\le k$ and dropping the right correction.
Use the sign first minus second throughout. Start from
$A_0=\{0\}$. For a candidate $F_k$, reject it if
\begin{equation}\label{eq:rejectlookup}
 F_{k-1}(d)-\partial_d F_k(w)\in A_{k-1}
             \quad\text{for some }d\ne0,\ w\in\F_5.
\end{equation}
Indeed, if its preceding expression is $a$, the closed sum is
$a-F_{k-1}(d)+\partial_d F_k(w)$. The right side
$F_{k-1}(d)-\partial_d F_k(w)$ in the membership test has projection
$-h_kd\ne0$, so a hit never comes from the empty path. A nonzero
final difference ensures the words are distinct. A shift starting
and ending at this one position could not preserve the check.
After the test, update
\[
 A_k=(A_{k-1}+\{b_k(d):d\in\F_5\})
         \cup\{F_k(d)-\partial_d F_{k-1}(v):d,v\in\F_5\}.
\]
The two parts respectively extend previous paths and start new
ones. An empty path in the first part corresponds to a start
with $v=0$. Every recorded value is realisable. Conversely, cutting
off the last step of any path places its value in one of these
two sets. Multiplicities are immaterial.

\paragraph{Optional size bounds.}
The following additional pruning speeds up one implementation.
A separate enumeration below omits all size tests. For
$1\le k\le11$ and $A_k(t)=A_k\cap\pi^{-1}(t)$ we have
\begin{equation}\label{eq:smalllookup}
       |A_k(t)|\le m-(11-k)+[t=0].
\end{equation}
To see this for $t\ne0$, continue the path with zero differences
except for one nonzero difference $d=-t/h_p$ at a chosen position
$k<p\le11$. Use right boundary $w=-d$ at $p$.
The amount added is
\[
              I_p(-t)=-F_{p-1}(d)-F_p(-d).
\]
All $11-k$ such amounts are different. In fact their negatives
are the contributions from a single nonzero letter $d$ at $p$.
Since $h_pd=-t$, all these words can be completed by the same
correction in slot 13. The remaining contributions agree. They all give the same trace by deleting the letter at
$p$. None of the additions may cancel an element of $A_k(t)$.
For $t=0$ and $k\le9$, first put a fixed nonzero difference
$d'$ at $k+1$, then cancel its projection by a single difference
at any of $p=k+2,\ldots,11$. The additions
$b_{k+1}(d')+I_p(-h_{k+1}d')$ are again distinct and cannot
cancel an element of $A_k(0)$. For $k\ge10$ the zero-fibre
bound is automatic. This proves~\eqref{eq:smalllookup}.

For the groups with cyclic 5-primary factor of order 25, at
$m=20$ and $k\le9$ we decrease the bound~\eqref{eq:smalllookup}
by one. At the final position $p=11$ of the above test, vary
the right boundary. For a fixed $d\ne0$, $\partial_d F_{11}(w)$
takes at least two values. Otherwise its constant value would
be killed by five while projecting to $P_{11}d\ne0$, which is
impossible in these groups. The resulting amounts at 11 are
distinct from all the earlier ones. In the single-letter test
give slot 12 a common entry $w+d$ and use a common correction
in slot 13. Relative to the common exterior contribution, the
amounts for $p<11$ stay fixed, and the amount at 11 becomes
$\partial_d F_{11}(w)-F_{10}(d)$. All these marked words
again share a trace. The same extra choice works
in the zero-fibre test with fixed first difference.

\subsection{Last two tables and finite results}

First run the test for $k=1,\ldots,11$. For every survivor
rebuild $A_{11}$ starting with $A_2=\{0\}$, using positions
3 through 11. Now slot 1 is free to enforce the check even
if the shift ends at 12 or 13. Apply~\eqref{eq:rejectlookup}
and the update at 12. Do the same at 13 with
$F_{13}(d)=-(0,c(d))$. Indeed the contribution of the endpoint
to the difference is
$c(z_{13})-c(z_{13}+e_{13})$, precisely
$\partial_{e_{13}}F_{13}(z_{13})$ in the second coordinate.
A common translation of both words can prescribe $z_{13}$
because $P_{13}=0\bmod5$. The terminal test therefore allows
\emph{all} endpoint tables, with no additivity assumption.

\paragraph{Reproduction.}
This pseudocode gives the full search with the optional
size tests. The table
$F_{13}$ can be tested using the same loop since $P_{13}=0\bmod5$.
All input arguments of tables are reduced modulo five.
\begin{center}
\begin{minipage}{0.94\linewidth}
\small
\begin{verbatim}
extend(k, previous, A):
  for F in all tables at k:
    if any previous[d] - F[w+d] + F[w] in A
       over nonzero d and all w: continue
    B = {a + F[d] - previous[d] : a in A, d in F_5}
    add {F[d] - previous[v+d] + previous[v] : d,v in F_5} to B
    if k <= 11 and any fibre exceeds its bound: continue
    save F in slot k, count this prefix
    if k == 11: rebuild B from slots 3..11 as above
    if k < 13: extend(k+1, F, B)
start with extend(1, zero table, {0})
\end{verbatim}
\end{minipage}
\end{center}
There are $m^4$ possibilities for a table with $F(0)=0$ and
$\pi F(d)=P_kd$. Rejecting a partial assignment as soon as an
available derivative fails the first test or the partial union
exceeds a size bound gives the same answer.

For speed, use symmetry reduction only on the first table. Use input rescalings
$d\mapsto ad$ combined with automorphisms of $L$ inducing
$a^{-1}$ on the projection. Every extension of a given first table
corresponds to an extension of each of its transforms. Order tables
by the base-$m$ number of the four lift indices at inputs
$1,2,3,4$, least significant first. Here $L$ is the product of
cyclic factors in the order shown below. The first is least
significant and projects by reduction. The lift index is the
integer representing the element divided by five and rounded down.
Keep the first table of each orbit and multiply by the number of
distinct first tables in its orbit to recover unnormalised counts.

The table gives the raw number of prefixes at step three, the first
step with no extension, and counts \emph{after} the first-table
normalisation for the last three steps. A tuple denotes the orders
of the cyclic factors.
\begin{center}
\small
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$m$& $L$ & Raw at 3 & First empty & At 11 & At 12 & At 13\\
\midrule
13&$(5,13)$&144&5&0&0&0\\
14&$(5,14)$&2\,016&7&0&0&0\\
15&$(75)$&9\,710&9&0&0&0\\
15&$(5,15)$&1\,440&4&0&0&0\\
16&$(5,16)$&181\,208&11&0&0&0\\
16&$(5,8,2)$&263\,504&6&0&0&0\\
16&$(5,4,4)$&92\,256&5&0&0&0\\
16&$(5,4,2,2)$&123\,840&5&0&0&0\\
16&$(5,2,2,2,2)$&0&3&0&0&0\\
17&$(5,17)$&660\,096&12&4&0&0\\
18&$(5,18)$&4\,154\,324&13&20&2&0\\
18&$(5,6,3)$&2\,526\,368&6&0&0&0\\
19&$(5,19)$&19\,083\,204&13&70&10&0\\
20&$(100)$&27\,268\,200&---&390&60&6\\
20&$(50,2)$&41\,652\,420&7&0&0&0\\
20&$(5,20)$&73\,146\,360&7&0&0&0\\
20&$(5,10,2)$&68\,331\,960&5&0&0&0\\
\bottomrule
\end{tabular}
\end{center}

This eliminates every possible augmented group $L$ of order
below 100.
For the cyclic group of order 100, expanding the six surviving
chains by the same joint symmetry gives exactly 160 distinct chains.
To check the identification, form for each binary pair
$(\epsilon_L,\epsilon_R)$ the following chain in $\Z_{100}$,
using least residues $0\le d\le4$,
\[
  F_i(d)=P_i d+
    5[d\ge3]\big(\epsilon_R[i=12]-\epsilon_L[i=1]\big)
                  \quad(1\le i\le13).
\]
For every unit $v\bmod100$, apply $F_i(d)\mapsto vF_i(v^{-1}d)$
with the input reduced modulo five. These four times forty chains
are precisely the expanded set. A unit multiplier is a renaming
of the reachable values. The input rescaling accounts for $\alpha$
in~\eqref{eq:endmod}. Attainability has already been proved, so
the necessary tests give an exact classification on the even digits.

\subsection{Checks of the finite enumeration}

\paragraph{With the size bound.}
In the full run the program \word{difference\_tables.cpp} takes
the argument \word{-{}-all}. The verifier compares every row,
including all 484 prefix representatives through level 11.
A separate count uses \word{check\_difference\_counts.cpp},
with prime-power factors, reversed differences and elementary
generators for the first-table symmetries. All $17\cdot11$
raw counts agree. A further check
for the two order-75 groups constructs rows by increments around
a five-cycle. These tests share the size bounds.

\paragraph{Eliminating the size filter.}
The alternative program \word{nocap.cpp} uses only the obstruction
from a completed shift. In particular it never uses
\eqref{eq:smalllookup} or its order-100 improvement. Write
$Q=-A_{k-1}$ and $B=F_{k-1}$. The allowed increments of $F$ are
\[
  D_d=\pi^{-1}(P_kd)\setminus(Q+B(d)),\qquad d\ne0 .
\]
Intersect $D_d$ with $-D_{-d}$ to account for the reverse edge.
A row assigns values to five vertices, with $F(0)=0$ and
$F(j)-F(i)\in D_{j-i}$ on every edge of the complete graph.
For $s=1$ or 2, put the vertices in order $0,s,-s,2s,-2s$.
At each vertex try every value satisfying all earlier edges.
Each admissible assignment occurs exactly once. Replace $Q$ by
\[
 Q\ \cup\!\!\bigcup_{e\in\F_5^\times}
 \left((Q+B(e)-F(e))\ \cup\
       \{\partial_e B(v)-F(e):v\in\F_5\}\right).
\]
On restarting at slot 3 the code uses $\varnothing$ instead of
$\{0\}$. Only zero can be missing at any later step. For $e\ne0$
its translate is supplied by $v=0$, and $e=0$ copies the set.
Zero never affects $D_d$, since $h_kd\ne0$.
First rows use reverse digit significance. Each symmetry generator
is checked for bijectivity, additivity and its action on $\pi$.

The $24\,005$ first-row orbits cover all $1\,559\,701$ rows
across the seventeen groups (\word{orbits.py}). At $m=19$ there
are $19\,083\,204$ raw prefixes at level 3 with the size bound and
$387\,423\,203\,220$ without it. Both searches agree on every
expanded prefix at levels 11 and 12 and on all 160 full chains.

\paragraph{A conditional certificate for the last two rows.}
The next checks start from the preceding enumeration.
They test candidate extensions without assuming that each
intermediate prefix can occur in a correct rule.
In \word{fixed\_pairs.csv}, each pair consists of distinct
checksum-valid even words sharing a trace. At row 12 their endpoints
agree, so the endpoint table cancels. Row 13 is $-c$. Each pair
forbids the difference of two new entries that would cancel the
earlier score difference. For each of the 484 prefixes,
\word{literal.py} tries all extensions avoiding these prohibitions
using the same $1\,415$ pairs at row 12 and $985$ at row 13.
It needs no shift recurrence.

Separately, \word{verify\_ends.py} tries all $85\,069\,236$ possible
rows over both steps, using $43\,000$ assignments of 480 pairs to
prefixes. Five variants of each pair give the lists above. At row
12 vary the common last digit and compensate in slot 1. At row
13 translate both words, since $P_{13}=0\bmod5$. Both checks give
these counts, with raw multiplicities in parentheses.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$ & Through 11 & Through 12 & Complete\\
\midrule
17 & $4\ (256)$ & $0$ & $0$\\
18 & $20\ (480)$ & $2\ (48)$ & $0$\\
19 & $70\ (5\,040)$ & $10\ (720)$ & $0$\\
20 & $390\ (10\,400)$ & $60\ (1\,600)$ & $6\ (160)$\\
\bottomrule
\end{tabular}
\end{center}

At $m=19$ the witnesses exclude every increment
$F_{13}(v+1)-F_{13}(v)$ for eight of the ten remaining prefixes.
The other two force the $\Z_{19}$ increment to be 2 or 9,
respectively, at every $v$. Its sum over five steps would be
10 or 7 modulo 19, whereas it must telescope to zero.

The witnesses need not list every collision. Each exclusion is
sound, and the survivors are precisely the 160 chains already
proved correct. The literal-symbol search
\word{check\_difference\_ends.cpp} agrees.
Thus the exclusion of smaller groups and the identification
of the equality cases use the full prefix coverage together with
the terminal checks.

\end{document}